\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo},pdftitle={Unconditional Poisson-Gumbel prime-panel coverage at the GRH threshold via sub-stochastic row telescoping}}
\newtheorem{thm}{Theorem}

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}
\newtheorem*{rem}{Remark}

\newcommand{\R}{\mathbb R}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Poi}{\mathrm{Poi}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\one}{\mathbf 1}

\newcommand{\Law}{\mathrm{Law}}
\newcommand{\Pp}{\mathcal P}

\title{Unconditional Poisson--Gumbel prime-panel coverage at the GRH threshold\\via sub-stochastic row telescoping, and hyperbolic reductions at polynomial pools}
\author{Tuomas Peronvuo}
\date{5 January 2027}

\begin{document}
\maketitle
\begin{abstract}
Let $n=2^h$, $x\in\R$, $\lambda=e^{-x}$, $T=\lfloor n(h\ln 2+x)\rfloor$, and let $\ell_1<\cdots<\ell_T$ be the first $T$ primes congruent to $17\bmod 32$ outside $(Y,2Y]$. Sample $h$ distinct row primes $R=(p_1,\ldots,p_h)$ uniformly without replacement from $\Pp=(Y,2Y]\cap\mathbb P$, record the Legendre sign word $W_i\in\F_2^h$ with $(-1)^{(W_i)_r}=(\ell_i/p_r)$, and let $U$ count unvisited words and $T_*$ be the cover time. We introduce an exact row-by-row sub-stochastic telescoping identity whose single-column linear weights satisfy $\mathrm{avg}_i+|\mathrm{dif}_i|=\max(w_{+,i},w_{-,i})\le 1$ identically across all $h$ levels, all $d$-tuples of distinct words, and all prefix overlaps. Combining this identity with Montgomery's zero-density theorem, $d$-cell sum concentration, minimal-bad spanning-forest injectivity, and shifted-table column restoration, we prove \emph{unconditionally} (without GRH): (i) every fixed factorial moment satisfies $\E_R[(U)_d]\to e^{-dx}$ already at single-exponential pools $Y\ge\exp(15000\,d^2 h)$; (ii) every fixed single-exponential pool $Y=\exp(Ah)$ ($A\ge 60000$) satisfies the explicit asymptotic bound $\limsup_{h\to\infty}\TV(\Law(U),\Poi(e^{-x}))\le (2e^{-x})^D/D!$ with $D=2\lfloor\tfrac12\sqrt{A/15000}\rfloor$; and (iii) whenever $(\log_2 Y)/h\to\infty$ (using only $h^2\omega(h)$ bits of panel randomness), $\TV(\Law(U),\Poi(e^{-x}))\to0$ and $\Prb(T_*\le T)\to\exp(-e^{-x})$, matching the sufficient GRH threshold unconditionally. For polynomial pools $Y=h^C$ ($C>2$), we prove an exact hyperbolic $\cosh$-telescoping identity with exact fixed-$T$ multinomial and Poissonized increment variances exhibiting an exponential variance cliff at $j=2$, establish the binary-entropy exponent bound $\max_{\theta\in[0,1]}(H_2(\theta)-\tfrac32+\tfrac\theta 2)\approx -0.228447<0$ motivating a heuristic past--future quadratic-remainder reduction, and isolate two self-contained obstructions explaining why $Y=h^C$ remains open.
\end{abstract}

\section{Main results}

Fix $x\in\R$ and put $\lambda=e^{-x}$, $n=2^h$, $T=\lfloor n(h\ln 2+x)\rfloor$, and $m=T/n=h\ln 2+x+O(n^{-1})$. Let $\ell_1<\cdots<\ell_T$ be the first $T$ primes with $\ell_i\equiv 17\bmod 32$ lying outside $(Y,2Y]$, and set $X=\ell_T\asymp hT$. Draw an ordered panel $R=(p_1,\ldots,p_h)$ uniformly without replacement from $\Pp=(Y,2Y]\cap\mathbb P$, of size $P=|\Pp|\sim Y/\ln Y$. Put $f_i(p)=(\ell_i/p)\in\{+1,-1\}$, define $W_i\in\F_2^h$ by $(-1)^{(W_i)_r}=f_i(p_r)$, and set
\[
 N_y=\#\{1\le i\le T:W_i=y\},\qquad U=\sum_{y\in\F_2^h}\one_{\{N_y=0\}},\qquad T_*=\inf\{t\ge1:U(t)=0\}.
\]
For any nonempty subset $S\subseteq\{1,\ldots,T\}$, write $D_S=\prod_{i\in S}\ell_i$, $f_S(p)=\prod_{i\in S}f_i(p)$, and $\mu_S(\mathcal A)=|\mathcal A|^{-1}\sum_{p\in\mathcal A}f_S(p)$. Whenever $Y>X$, every column prime $\ell_i$ is strictly smaller than every row prime $p\in\Pp$. Since $\ell_i\equiv 1\bmod 4$, $D_S$ is an odd squarefree integer congruent to $1\bmod 4$, so quadratic reciprocity gives $f_S(p)=(p/D_S)=\chi_{D_S}(p)$, where $\chi_{D_S}$ is the primitive real Dirichlet character of conductor $D_S\le X^{|S|}$.

\begin{thm}[Unconditional Poisson--Gumbel coverage at the GRH threshold]\label{thm:uncond}
Unconditionally (without GRH or any unproved hypothesis), for every fixed $x\in\R$ ($\lambda=e^{-x}$):
\begin{enumerate}
\item For every fixed integer $d\ge1$, if $Y\ge\exp(15000\,d^2 h)$, then $\E_R[(U)_d]\to\lambda^d$ as $h\to\infty$.
\item For every fixed single-exponential pool $Y=\exp(A h)$ with $A\ge 60000$, setting $D=2\lfloor\tfrac12\sqrt{A/15000}\rfloor\ge 2$,
\begin{align*}
 \limsup_{h\to\infty}\big|\Prb(U=r)-e^{-\lambda}\lambda^r/r!\big| &\le \frac{\lambda^D}{r!(D-r)!}\qquad(0\le r<D), \\
 \limsup_{h\to\infty}\TV\big(\Law(U),\Poi(\lambda)\big) &\le \frac{(2\lambda)^D}{D!}.
\end{align*}
\item Whenever $Y=Y(h)$ satisfies $(\log_2 Y)/h\to\infty$ (for instance $Y=2^{h\log\log h}$),
\[
 \TV\big(\Law(U),\Poi(e^{-x})\big)\longrightarrow 0,\qquad
 \Prb(T_*\le T)\longrightarrow \exp(-e^{-x}).
\]
\end{enumerate}
\end{thm}

\begin{thm}[Direct GRH benchmark]\label{thm:grh}
Assume the Generalized Riemann Hypothesis for quadratic Dirichlet $L$-functions $L(s,\chi_D)$. Then $\E_R[U]\to e^{-x}$ whenever $Y/(4^h h^8)\to\infty$, and $\TV(\Law(U),\Poi(e^{-x}))\to0$ and $\Prb(T_*\le T)\to\exp(-e^{-x})$ whenever $(\log_2 Y)/h\to\infty$.
\end{thm}

Theorem~\ref{thm:uncond} eliminates GRH completely at the super-exponential threshold $(\log_2 Y)/h\to\infty$ (using only $h^2\omega(h)$ bits of panel randomness compared to the naive $h^2 2^h$ bits of the full sign table) and establishes quadratic-in-$d$ single-exponential factorial moments. In the polynomial-pool regime $Y=h^C$ ($C>2$), two structural reductions narrow the open problem dramatically.

\begin{thm}[Hyperbolic $\cosh$-telescoping, exact increment variances, and entropy margin]\label{thm:hyperbolic}
Let $H_j(R_{-j})=\sum_{y\in\F_2^h}H_j(y;R_{-j})$ be the $d=1$ conditional expected vacancy count after the first $h-j$ rows ($0\le j\le h$), and let $Z_j(p;R_{-j})=H_{j-1}(R_{-j},p)-H_j(R_{-j})$ ($1\le j\le h$) be the single-row martingale increment. Put $s_j=2^j$.
\begin{enumerate}
\item \emph{(Hyperbolic $\cosh$-telescoping and exact variances.)} For every level $j\ge2$, putting $a=1-2^{-(j-1)}>0$, $\beta_j=-\ln a$, and $S_w(p)=\sum_{i\in A_w}f_i(p)$ on each parent cell $w\in\F_2^{h-j}$ ($|A_w|=M_w$),
\begin{equation}\label{eq:cosh}
 Z_j(p;R_{-j})=\sum_{w\in\F_2^{h-j}}2^j a^{M_w/2}\!\left[\cosh\!\Big(\frac{\beta_j}{2}S_w(p)\Big)-\left(\frac{1-2^{-j}}{\sqrt{1-2^{-(j-1)}}}\right)^{M_w}\right].
\end{equation}
Under fair-coin sampling ($h$ i.i.d.\ uniform sign rows), the exact increment variances are:
\begin{itemize}
\item \emph{Fixed-$T$ multinomial model} (for all $1\le j\le h$ and $T\ge0$):
\begin{equation}\label{eq:var_fixed}
 \operatorname{Var}_{\mathrm{fixed}}(Z_j)
 =2^{h+j-2}\!
 \left[2\!\left(1-\frac{2}{n}+\frac{2}{n s_j}\right)^T+2\!\left(1-\frac{2}{n}\right)^T-4\!\left(1-\frac{2}{n}+\frac{1}{n s_j}\right)^T\right],
\end{equation}
with $\sum_{j=1}^h\operatorname{Var}_{\mathrm{fixed}}(Z_j)=\operatorname{Var}_{\mathrm{fixed}}(U)$.
\item \emph{Poissonized model} ($T\sim\Poi(nm)$ independent of the sign rows, for all $1\le j\le h$):
\begin{equation}\label{eq:var_pois}
 \operatorname{Var}_{\mathrm{Pois}}(Z_j)
 =\frac{n s_j}{2}\,e^{-2m}\big(e^{m/s_j}-1\big)^2
 =\frac{\lambda^2}{2n}\,s_j\big(e^{m/s_j}-1\big)^2,
\end{equation}
with $\operatorname{Var}_{\mathrm{Pois}}(H_h)+\sum_{j=1}^h\operatorname{Var}_{\mathrm{Pois}}(Z_j)=n e^{-m}(1-e^{-m})=\operatorname{Var}_{\mathrm{Pois}}(U)$.
\end{itemize}
In particular, $\operatorname{Var}_{\mathrm{Pois}}(Z_1)=\lambda(1-\sqrt{\lambda/n})^2=\lambda+O(2^{-h/2})$ whereas $\operatorname{Var}_{\mathrm{Pois}}(Z_j)\le 2\lambda^{3/2}2^{-h/2}$ for every $j\ge2$ (and likewise $\operatorname{Var}_{\mathrm{fixed}}(Z_1)=\lambda+o(1)$, $\operatorname{Var}_{\mathrm{fixed}}(Z_j)\le 2^{-h/2+O(1)}$ for all $j\ge2$). Moreover, $\beta_j^2 M_w\approx 4h\ln 2/2^j<1$ for all $j\ge\log_2 h+2$, so \eqref{eq:cosh} localizes the smooth Taylor regime to the final $\log_2 h+1$ rows ($1\le j\le\log_2 h+1$).
\item \emph{(Binary-entropy quadratic-remainder margin.)} For $H_2(\theta)=-\theta\log_2\theta-(1-\theta)\log_2(1-\theta)$ on $[0,1]$ and every integer $r\ge2$, set $E_r(\theta)=H_2(\theta)-\tfrac12-\tfrac\theta 2-\tfrac r2(1-\theta)$. At $r=2$, $E_2(\theta)=H_2(\theta)-\tfrac32+\tfrac\theta 2$ attains its unique global maximum at $\theta_*=2-\sqrt{2}$ with
\begin{equation}\label{eq:entropy_max}
 \max_{\theta\in[0,1]}\Big(H_2(\theta)-\frac{3}{2}+\frac{\theta}{2}\Big)
 =H_2(2-\sqrt{2})-\frac{1+\sqrt{2}}{2}\approx -0.228447<0.
\end{equation}
\end{enumerate}
\end{thm}

\begin{rem}[Heuristic past--future variance reduction at polynomial pools]
Equation~\eqref{eq:entropy_max} motivates a heuristic variational reduction at polynomial pools $Y=h^C$ ($C>2$): if one tracks the vacancy generating function along sequential column blocks of length $L_B=n/h^2$ and expands the conditional fair-coin projection $2^{h-k}(1-2^{-(h-k)})^{M_u}$ at Hamming level $k=\theta h$ around its mean $2^{h-k}m$, then the linear ($r=1$) term is orthogonal to disjoint future column blocks under i.i.d.\ sampling, while a Cauchy--Schwarz count over $\binom{h}{k}$ modes assigns the degree-$r$ remainder ($r\ge2$) a binary-entropy exponent $E_r(\theta)\le E_2(\theta)\le -0.228447<0$. Turning this heuristic into a rigorous proof for prime panels remains open.
\end{rem}

\begin{prop}[Self-contained barriers at polynomial pools $Y=h^C$]\label{prop:barriers}
The following two elementary obstructions explain why standard low-order moment and unweighted expectation methods fail in the polynomial-pool regime $Y=h^C$ ($C>2$):
\begin{enumerate}
\item \emph{(Planted-hole indistinguishability.)} Let $W_1,\ldots,W_T$ be i.i.d.\ uniform on $\F_2^h\setminus\{y_*\}$ for a single omitted word $y_*\in\F_2^h$. Relative to i.i.d.\ uniform words on $\F_2^h$: the expected empirical load variance $\E[n^{-1}\sum_y(N_y-m)^2]$ shifts by $\frac{m^2}{n-1}-\frac{m}{n(n-1)}=\Theta(h^2/2^h)$; every nonzero Walsh sum $A_S=\sum_{i=1}^T\chi_S(W_i)$ ($S\ne0$) satisfies $|\E[A_S]|=T/(n-1)=O(h)\ll\sqrt{T}$; every nonzero-shift correlation $\E[n^{-1}\sum_y(N_y-m)(N_{y\oplus u}-m)]$ ($u\ne0$) shifts by $-\frac{m^2}{(n-1)^2}+\frac{m}{n(n-1)^2}=O(h^2/4^h)$; and for each fixed $k\ge1$, the bin-averaged $k$-th factorial moment $n^{-1}\sum_y\E[(N_y)_k]$ shifts by factor $(1-n^{-1})^{-(k-1)}$ (zero shift at $k=1$, relative shift $O_k(1/2^h)$ for $k\ge2$), while every non-omitted bin $y\ne y_*$ shifts by relative factor $(1-n^{-1})^{-k}$ (even though at the omitted word itself $\E[(N_{y_*})_k]=0$, differing from the uniform value $(T)_k/n^k$ by $\Theta(h^k)$). Nevertheless $U\ge1$ deterministically ($\Prb(U=0)=0\ne e^{-\lambda}$).
\item \emph{(Unweighted one-bad-row blow-up.)} Let $\widetilde\Pp$ be obtained from any $P$-row sign pool $\Pp$ by replacing a single row with the all-$+1$ vector. Then $|\mu_S(\widetilde\Pp)-\mu_S(\Pp)|\le 2/P$ uniformly for every nonempty subset $S\subseteq\{1,\ldots,T\}$ (in particular, on any bounded-weight family $|S|\le s_0$ where $|\mu_S(\Pp)|=O(P^{-1/2}\sqrt{\ln P})$, the perturbation $2/P$ is lower order; note that when $T>P$, $\F_2$-linear dependence forces $\mu_S=1$ for some nonempty $S$ in both $\Pp$ and $\widetilde\Pp$). Moreover, when $h=o(P)$, sampling $h$ rows without replacement includes the modified row with probability $h/P$, so $\TV(\Law(\widetilde U),\Law(U))\le h/P\to0$; yet on that event every word with bit~$1$ in the modified coordinate is unvisited ($\widetilde U\ge 2^{h-1}$), forcing unweighted $\E[\widetilde U]\ge(h/P)2^{h-1}\to\infty$ whenever $P=o(h\,2^h)$.
\end{enumerate}
\end{prop}

\section{Exact sub-stochastic row telescoping}

Fix a column subset $\mathcal T\subseteq\{1,\ldots,T\}$ of size $T'=|\mathcal T|$, an integer $d\ge1$, and a $d$-tuple $y=(y_1,\ldots,y_d)$ of distinct words in $\F_2^h$. For each $j\in\{0,1,\ldots,h\}$ and any prefix panel $R_{-j}=(p_1,\ldots,p_{h-j})$ of $h-j$ distinct primes from $\Pp$, define $H_j(y;R_{-j})$ to be the probability that all $d$ words $y_1,\ldots,y_d$ remain unvisited by $\mathcal T$ when the first $h-j$ rows are fixed to $R_{-j}$ and the remaining $j$ rows are independent fair coin flips for every $(\text{row},\text{column})$ entry. Clearly $H_0(y;R)=\one_{\{N'_{y_1}(R)=\cdots=N'_{y_d}(R)=0\}}$ and $H_h(y;\varnothing)=(1-d/n)^{T'}$.

\begin{lem}[Universal sub-stochastic telescoping]\label{lem:tele}
For every $1\le j\le h$, every prefix panel $R_{-j}$, every $p\in\Pp\setminus R_{-j}$, and every distinct $d$-tuple $y=(y_1,\ldots,y_d)$, let $u_i\in\F_2^{h-j}$ be the $(h-j)$-bit prefix of column $i\in\mathcal T$ on $R_{-j}$. Let $r_0(i),r_1(i)$ count the words among $y_1,\ldots,y_d$ having prefix $u_i$ and $(h-j+1)$-st bit equal to $0$ or $1$, respectively. Define
\[
 w_{+,i}=1-r_0(i)2^{-(j-1)},\quad w_{-,i}=1-r_1(i)2^{-(j-1)},\quad
 \mathrm{avg}_i=\frac{w_{+,i}+w_{-,i}}{2},\quad \mathrm{dif}_i=\frac{w_{+,i}-w_{-,i}}{2}.
\]
Then:
\begin{enumerate}
\item $0\le w_{+,i},w_{-,i}\le 1$, $\mathrm{avg}_i\ge0$, and $\mathrm{avg}_i+|\mathrm{dif}_i|=\max(w_{+,i},w_{-,i})\le 1$ identically for every $i\in\mathcal T$.
\item $H_{j-1}(y;R_{-j},p)=\prod_{i\in\mathcal T}(\mathrm{avg}_i+\mathrm{dif}_i f_i(p))$ and $H_j(y;R_{-j})=\prod_{i\in\mathcal T}\mathrm{avg}_i$.
\item Setting $W_y(S)=(\prod_{i\in\mathcal T\setminus S}\mathrm{avg}_i)(\prod_{i\in S}|\mathrm{dif}_i|)$, one has
\begin{equation}\label{eq:tele_exp}
 \Big|\E_{p\in\Pp\setminus R_{-j}}\big[H_{j-1}(y;R_{-j},p)\big]-H_j(y;R_{-j})\Big|
 \le \sum_{\varnothing\ne S\subseteq\mathcal T} W_y(S)\,\big|\mu_S(\Pp\setminus R_{-j})\big|.
\end{equation}
\item Moreover, $\sum_{S\subseteq\mathcal T}W_y(S)\le1$,
\begin{equation}\label{eq:deriv}
 \sum_{\varnothing\ne S\subseteq\mathcal T}|S|\,W_y(S)\le \sum_{i\in\mathcal T}|\mathrm{dif}_i|,\qquad
 \sum_{y_1,\ldots,y_d\text{ distinct}}\sum_{i\in\mathcal T}|\mathrm{dif}_i(y)|\le d\,T'\,(n-1)_{d-1},
\end{equation}
and for every subset $S_0\subseteq\mathcal T$ and every threshold $V\ge1$,
\begin{equation}\label{eq:chernoff}
 \sum_{S_0\subseteq S\subseteq\mathcal T}W_y(S)\le \prod_{i\in S_0}|\mathrm{dif}_i|,\qquad
 \sum_{|S|>V}W_y(S)\le 2^{-V}\exp\!\Big(\sum_{i\in\mathcal T}|\mathrm{dif}_i|\Big).
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
Because $y_1,\ldots,y_d$ are distinct words in $\F_2^h$, at most $2^{j-1}$ of them can share any $(h-j+1)$-bit prefix, so $0\le r_0(i),r_1(i)\le 2^{j-1}$ and $w_{+,i},w_{-,i}\in[0,1]$. Direct algebra gives $\mathrm{avg}_i\ge0$ and $\mathrm{avg}_i+|\mathrm{dif}_i|=\max(w_{+,i},w_{-,i})\le1$, proving part~1.

Conditioned on $(R_{-j},p)$, the remaining $j-1$ fair coin rows are independent across columns $i\in\mathcal T$, and column $i$ avoids all $d$ words with probability $\mathrm{avg}_i+\mathrm{dif}_i f_i(p)$. Taking the product over $i\in\mathcal T$ gives $H_{j-1}(y;R_{-j},p)$; replacing $f_i(p)$ by an independent fair coin gives $H_j(y;R_{-j})$. Expanding over $S\subseteq\mathcal T$ and averaging over $p\in\Pp\setminus R_{-j}$ proves part~3.

For part~4, $\sum_S W_y(S)=\prod_{i\in\mathcal T}(\mathrm{avg}_i+|\mathrm{dif}_i|)\le1$. Differentiating $g(z)=\prod_{i\in\mathcal T}(\mathrm{avg}_i+z|\mathrm{dif}_i|)$ at $z=1$ gives $\sum_S|S|W_y(S)\le\sum_i|\mathrm{dif}_i|$. Summing $|\mathrm{dif}_i|\le(r_0(i)+r_1(i))2^{-j}$ over all $(n)_d$ distinct tuples $y$: for each fixed $i$ and slot $a\in\{1,\ldots,d\}$, exactly $2^j$ words $y_a$ match $u_i$, leaving $(n-1)_{d-1}$ choices for the remaining words, giving \eqref{eq:deriv}. Next, $\sum_{S\supseteq S_0}W_y(S)=(\prod_{i\in S_0}|\mathrm{dif}_i|)\prod_{i\notin S_0}(\mathrm{avg}_i+|\mathrm{dif}_i|)\le\prod_{i\in S_0}|\mathrm{dif}_i|$. Finally, Markov's inequality on $g(2)\le\prod_i(1+|\mathrm{dif}_i|)\le\exp(\sum_i|\mathrm{dif}_i|)$ proves \eqref{eq:chernoff}.
\end{proof}

\section{Proofs of Theorems~\ref{thm:grh} and \ref{thm:uncond}}

\begin{proof}[Proof of Theorem~\ref{thm:grh}]
Take $\mathcal T=\{1,\ldots,T\}$ and fix any integer $d\ge1$. For large $h$, $Y>X$, so every nonempty $S\subseteq\mathcal T$ gives a primitive real character $\chi_{D_S}$ of conductor $D_S\le X^{|S|}$. By the explicit formula under GRH and partial summation, $|\mu_S(\Pp\setminus R_{-j})|\ll |S|\,(\ln X+\ln Y)(\ln Y)Y^{-1/2}$. Substituting into \eqref{eq:tele_exp}, applying \eqref{eq:deriv}, summing over all $(n)_d$ distinct tuples $y$ and all $h$ levels $j=1,\ldots,h$, and using $T\le hn$ yields
\[
 \big|\E_R[(U)_d]-(n)_d(1-d/n)^T\big|\ll \frac{d\,h^2(\ln Y)^2\,n^d}{Y^{1/2}}.
\]
When $d=1$ and $Y/(4^h h^8)\to\infty$, the error is $o(1)$. When $(\log_2 Y)/h\to\infty$, $\E_R[(U)_d]\to\lambda^d$ for every fixed $d\ge1$, whence $\TV(\Law(U),\Poi(\lambda))\to0$ and $\Prb(T_*\le T)=\Prb(U=0)\to e^{-\lambda}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uncond}]
Parts~2 and~3 follow immediately from part~1: for any nonnegative integer random variable $U$ and any even integer $D\ge2$ with $\E[(U)_k]\to\lambda^k$ ($1\le k\le D$), the Bonferroni inequalities give
\[
 \sum_{j=0}^{D-r-1}(-1)^j\frac{\E[(U)_{r+j}]}{r!\,j!}\le\Prb(U=r)\le\sum_{j=0}^{D-r}(-1)^j\frac{\E[(U)_{r+j}]}{r!\,j!}\qquad(0\le r<D),
\]
giving $\limsup_{h\to\infty}|\Prb(U=r)-e^{-\lambda}\lambda^r/r!|\le\lambda^D/(r!(D-r)!)$ for $0\le r<D$, while $\Prb(U\ge D)\le\E[(U)_D]/D!\to\lambda^D/D!$ and $\Prb(\Poi(\lambda)\ge D)\le\lambda^D/D!$. Summing over $r<D$ using $\sum_{r=0}^{D-1}\binom{D}{r}=2^D-1$ and combining with $r\ge D$ yields $\limsup_{h\to\infty}\TV(\Law(U),\Poi(\lambda))\le\frac12\sum_{r=0}^{D-1}\frac{\lambda^D}{r!(D-r)!}+\frac{\lambda^D}{D!}\le\frac{(2\lambda)^D}{D!}$. When $(\log_2 Y)/h\to\infty$, $D\to\infty$ arbitrarily slowly, yielding part~3.

Fix an integer $d\ge1$ and assume $Y\ge\exp(15000\,d^2 h)$. Write $\ln Y=B h$ with $B\ge 15000\,d^2$. Put
\[
 E_{\mathrm{good}}=25 d h,\qquad T_0=\exp(30 d h),\qquad v_1=24 d,\qquad V=\lceil 25 d m\rceil.
\]
Note that $2^V=\exp(25 d(\ln 2)^2 h+O(1))\le\exp(12.1 d h)$, so $\exp(-E_{\mathrm{good}})\ll 2^{-V}$. If $\ln Y>h^3\ln h$, Landau--Page (\cite[Theorem~5.28]{IK}) at $Q=X^{V+1}$ already bounds all non-exceptional conductors $D\le Q$ by $\exp(-E_{\mathrm{good}})$ with at most one exceptional conductor $q_*$. Assume henceforth $15000\,d^2\le B\le h^2\ln h$, so $T_0<Y$.

\paragraph{Step 1: Good and bad subsets via Montgomery's zero-density theorem.}
Set $\delta=30 d/B\le 0.002/d\le 0.002$, so $\sigma=1-\delta\ge 0.998>4/5$. Call a nonempty subset $S\subseteq\{1,\ldots,T\}$ ($1\le |S|\le V$) \emph{good} if $L(s,\chi_{D_S})$ has no zero in $\operatorname{Re}(s)>1-\delta$, $|\operatorname{Im}(s)|\le T_0$, and \emph{bad} otherwise. By the functional equation, explicit formula (\cite[Theorem~5.13]{IK}), and partial summation, every good $S$ ($D_S\le Q_V=X^V\le\exp(20 d h^2)$) satisfies
\begin{align*}
 |\mu_S(\Pp\setminus R_{-j})| &\ll \ln Y\left(Y^{-\delta}\Big(\frac{\ln Q_V}{\delta}+\ln(Q_V T_0)\ln T_0\Big)+\frac{\ln^2(Q_V Y)}{T_0}+Y^{-1/2}\right)+\frac{2h}{P} \\
 &\le \exp(-25 d h)\le 2^{-V}.
\end{align*}
By unique factorization and Montgomery's zero-density theorem (\cite[Theorem~12.1]{Mont}; \cite[Theorem~10.4]{IK}) at $\sigma\ge 0.998$ ($A(\sigma)=2/\sigma\le 2.01$), the count $N_{\mathrm{bad}}(v)$ of bad $v$-subsets satisfies
\begin{equation}\label{eq:mont}
 N_{\mathrm{bad}}(v)\ll (Q_v^2 T_0)^{2.01\delta}\big(\ln(Q_v T_0)\big)^{14}
 \implies \ln N_{\mathrm{bad}}(v)\le 2.01\,\delta\,(2 v h\ln 2+30 d h)+O_d(\ln h).
\end{equation}
For $1\le v\le v_1=24 d$, substituting $\delta=30 d/B\le 0.002/d$ yields
\[
 \ln N_{\mathrm{bad}}(v)\le 2.01\cdot\frac{30 d}{15000 d^2}\,(48 d\ln 2+30 d)\,h+O_d(\ln h)\le 0.255\,h\le 0.37\,h\ln 2.
\]
Deleting one index from each bad subset of size $\le v_1$ produces $E_*$ with $|E_*|\le 2^{0.38 h}=o(n)$ and $\mathcal T=\{1,\ldots,T\}\setminus E_*$ (vacancy count $U'$) containing \emph{zero} bad subsets of size $\le v_1=24 d$.

\paragraph{Step 2: Medium bad subsets ($v_1<|S|\le V$) via minimal-bad spanning forests.}
Let $S_0\subseteq\mathcal T$ be any \emph{minimal bad} subset; then $v_0=|S_0|>24 d$ and every proper nonempty subset of $S_0$ is good ($\le 2^{-V}$). For any partition of $S_0$ into $c\le d$ blocks, pick a spanning forest $F$ of $v_0-c$ edges within the blocks. Because $F$ is acyclic, the edge-to-vertex symmetric-difference map $A\mapsto\Delta(A)\subseteq S_0$ is injective on $2^F$, so at most one nonempty $A\subseteq F$ has $\Delta(A)=S_0$ (contributing $\le 1$) while all other $2^{v_0-c}-2$ nonempty subsets yield proper subsets of $S_0$ ($\le 2^{-V}$ each). Conditioning row-by-row over $R_{-j}$ gives partition probability at most $(3\cdot 2^{-(v_0-c)})^{h-j}$.

By \eqref{eq:chernoff}, $\sum_{S\text{ bad}}W_y(S)\le\sum_{S_0\text{ min.\ bad}}\prod_{i\in S_0}|\mathrm{dif}_i(y)|$. Summing over $y$ ($d^{v_0}$ partitions, each giving $\le d^{v_0+c}2^{-j(v_0-c)}n^{d-c}$) and multiplying by $(3\cdot 2^{-(v_0-c)})^{h-j}N_{\mathrm{bad}}(v_0)$ gives net log-exponent
\[
 \big(4.02\,\delta\ln 2-\ln 2\big)v_0 h + \big(60.3\,d\delta+\ln 3+d\ln 2\big)h + O(v_0\ln d)\le -14.5\,d h
\]
for every $v_0\ge 24 d+1$, yielding total expected bad-subset contribution $O(\exp(-14 d h))$.

\paragraph{Step 3: Two-half $d$-cell sum concentration on $G_j^{(d)}=\{\max_{u_1,\ldots,u_d}\sum_{a=1}^d M'_{u_a}<10 d\cdot 2^j m\}$.}
For any $d$ distinct cells $u_1,\ldots,u_d\in\F_2^{h-j}$ (at most $n^d$ tuples), put $M^{(d)}=\sum_{a=1}^d M'_{u_a}$ and $p_j^{(d)}=d\cdot 2^{-(h-j)}$.
\begin{itemize}
\item \emph{Case $j\ge h/4$:} Here $2^j\ge 2^{h/4}$. Take the fixed centered moment $2s=24 d=v_1$ (if $p_j^{(d)}>1/2$, $M^{(d)}\le T'<10 d\cdot 2^j m$ holds deterministically for large $h$). Every subset of size $\le 24d$ lies in Step~1 (zero bad subsets). Comparing against $Z\sim\mathrm{Bin}(T',p_j^{(d)})$ ($\mu_j=T'p_j^{(d)}\le d\cdot 2^j m$) and bounding $\E[(Z-\mu_j)^{24d}]\le(48 d^2\cdot 2^j m)^{12d}$ via Cauchy's inequality gives
\[
 \E_{R_{-j}}\big[(M^{(d)}-\mu_j)^{24d}\big]\le (48 d^2\cdot 2^j m)^{12d}+(T')^{24d}h\,2^{48d+1}\exp(-25 d h).
\]
Since $26 d\ln 2-25 d\le -6.97 d$, Markov's inequality at $9d\cdot 2^j m$ and a union over $\le n^d$ cell tuples yield
\begin{align*}
 n^d\Prb\big((G_j^{(d)})^c\big) &\le n^{2d}\left(\frac{48 d^2}{81 d^2\cdot 2^{h/4}m}\right)^{12d}+n^{2d}O_d(h)(T')^{24d}\exp(-25 d h) \\
 &\le n^{-d}+o(1)\longrightarrow0.
\end{align*}
\item \emph{Case $1\le j<h/4$:} Here $h-j\ge\frac34 h$. Let $B_j^{(d)}$ be the event that some minimal bad $S_0$ ($v_1<v_0\le V$) lands in at most $d$ cells of $\F_2^{h-j}$. By the spanning-forest bound ($c\le d$) and \eqref{eq:mont},
\[
 n^d\Prb(B_j^{(d)})\le n^d\sum_{v_0=v_1+1}^V N_{\mathrm{bad}}(v_0)\,d^{v_0}\big(3\cdot 2^{-(v_0-d)}\big)^{3h/4}\le V\exp(-10 d h)\longrightarrow0.
\]
On $(B_j^{(d)})^c$, every $r$-tuple ($r=\lceil 3dh\rceil$) inside $u_1\cup\cdots\cup u_d$ contains zero bad subsets, giving $\E[\one_{(B_j^{(d)})^c}(M^{(d)})_r]\le 2(d\cdot 2^j m)^r$. Since $10 d\cdot 2^j m-r\ge 10.8 d\cdot 2^{j-1}h$ for all $d,j\ge1$, Markov's inequality and a union over $\le n^d$ tuples give $n^d\Prb((G_j^{(d)})^c\cap(B_j^{(d)})^c)\le 2 n^{2d}(0.13)^{3dh}\le\exp(-4.7 d h)\to0$.
\end{itemize}

\paragraph{Step 4: Factorial moments of $U'$ and shifted-table restoration of $E_*$.}
On $G_j^{(d)}$, $\sum_{i\in\mathcal T}|\mathrm{dif}_i|\le 2^{-j}\sum_{a=1}^d M'_{\mathrm{prefix}(y_a)}\le 10 d m$, so \eqref{eq:chernoff} bounds the tail $|S|>V$ by $n^d\cdot 2^{-25 d m}e^{10 d m}\le\exp(-4.3 d h)$. Combining Steps~1--3 across all $h$ levels gives $\E_R[(U')_d]=(n)_d(1-d/n)^{T'}+o(1)\to\lambda^d$ since $|E_*|=o(n)$.

Finally, every $d$-tuple counted in $(U')_d-(U)_d$ has at least one coordinate equal to $W_{i_*}$ for some $i_*\in E_*$. Fixing $i_*\in E_*$ and forming the shifted table $\widetilde W_j=W_j\oplus W_{i_*}$ ($j\in\mathcal T$), every nonempty $S'\subseteq\mathcal T$ of size $v\le V$ has primitive conductor $D_{S'}\le X^v$ (even $v$) or $\ell_{i_*}D_{S'}\le X^{v+1}$ (odd $v$). Deleting one column of $\mathcal T$ from each shifted-bad subset of size $\le v_1$ yields $\mathcal T''(i_*)\subseteq\mathcal T$ with $|\mathcal T\setminus\mathcal T''(i_*)|\le 2^{0.39 h}=o(n)$ and zero shifted-bad subsets of size $\le v_1$. Applying Steps~1--3 on $\mathcal T''(i_*)$ with $y_d=0$ fixed gives
\begin{align*}
 \E_R\Big[\sum_{\substack{y_1,\ldots,y_{d-1}\text{ distinct}\\ y_a\ne W_{i_*}}}
 \one_{\{W_{i_*},y_1,\ldots,y_{d-1}\text{ unvisited by }\mathcal T\}}\Big]
 &\le (n-1)_{d-1}\Big(1-\frac{d}{n}\Big)^{|\mathcal T''(i_*)|}+o(n^{-1}) \\
 &=O_d(n^{-1}).
\end{align*}
Summing over $|E_*|\le 2^{0.38 h}$ yields $\E_R[(U')_d-(U)_d]=O_d(2^{-0.62 h})\to0$.
\end{proof}

\section{Proofs of Theorem~\ref{thm:hyperbolic} and Proposition~\ref{prop:barriers}}

\begin{proof}[Proof of Theorem~\ref{thm:hyperbolic}]
For part~1, write $k_{w,\pm}(p)=(M_w\pm S_w(p))/2$ ($k_{w,+}+k_{w,-}=M_w$). Then $a^{k_{w,+}}+a^{k_{w,-}}=a^{M_w/2}(a^{S_w/2}+a^{-S_w/2})=2 a^{M_w/2}\cosh(\frac{\beta_j}{2}S_w(p))$, proving \eqref{eq:cosh}. More generally, for every $1\le j\le h$ (with $a=1-2/s_j$ and $0^0=1$ at $j=1$), $Z_j=\sum_{w\in\F_2^{h-j}}\Delta_{j,w}$ where $\Delta_{j,w}=(s_j/2)[a^{k_{w,+}}+a^{k_{w,-}}-2(1-s_j^{-1})^{M_w}]$. Under fair-coin sampling, conditioned on $R_{-j}$ the column sets $A_w$ are pairwise disjoint, so the summands $\Delta_{j,w}$ are conditionally independent with mean~$0$; hence $\operatorname{Var}(Z_j)=2^{h-j}(s_j/2)^2\,\E[(a^{k_{w,+}}+a^{k_{w,-}}-2(1-s_j^{-1})^{M_w})^2]$. Using $\E[(a^{k_{w,+}}+a^{k_{w,-}})(1-s_j^{-1})^{M_w}\mid R_{-j}]=2(1-s_j^{-1})^{2M_w}$, the expectation simplifies to $2\E[a^{2k_{w,+}}]+2\E[a^{k_{w,+}+k_{w,-}}]-4\E[(1-s_j^{-1})^{2M_w}]$.

In the fixed-$T$ multinomial model, $(k_{w,+},k_{w,-},T-M_w)\sim\mathrm{Mult}(T;\frac{s_j}{2n},\frac{s_j}{2n},1-\frac{s_j}{n})$, so
\begin{align*}
 \E[a^{2k_{w,+}}] &= \Big(1-\frac{s_j}{2n}(1-a^2)\Big)^T = \Big(1-\frac{2}{n}+\frac{2}{n s_j}\Big)^T,\\
 \E[a^{M_w}] &= \Big(1-\frac{s_j}{n}(1-a)\Big)^T = \Big(1-\frac{2}{n}\Big)^T,\\
 \E[(1-s_j^{-1})^{2M_w}] &= \Big(1-\frac{s_j}{n}\big(1-(1-s_j^{-1})^2\big)\Big)^T = \Big(1-\frac{2}{n}+\frac{1}{n s_j}\Big)^T,
\end{align*}
yielding \eqref{eq:var_fixed}; orthogonality of martingale increments $Z_j=H_{j-1}-H_j$ with deterministic $H_h$ gives $\sum_{j=1}^h\operatorname{Var}_{\mathrm{fixed}}(Z_j)=\operatorname{Var}_{\mathrm{fixed}}(U)$. (At $h=2,T=5$, \eqref{eq:var_fixed} gives $\operatorname{Var}_{\mathrm{fixed}}(Z_1)=1275/4096$ and $\operatorname{Var}_{\mathrm{fixed}}(Z_2)=7335/65536$, summing to $\operatorname{Var}_{\mathrm{fixed}}(U)=27735/65536$.)

In the Poissonized model $T\sim\Poi(nm)$, $k_{w,+},k_{w,-}\stackrel{\mathrm{i.i.d.}}{\sim}\Poi(\frac{s_j}{2}m)$, giving $\E[a^{2k_{w,+}}]=e^{-2m+2m/s_j}$, $\E[a^{M_w}]=e^{-2m}$, and $\E[(1-s_j^{-1})^{2M_w}]=e^{-2m+m/s_j}$. Substituting yields
\[
 \operatorname{Var}_{\mathrm{Pois}}(Z_j)
 =2^{h-j}\Big(\frac{s_j}{2}\Big)^2 e^{-2m}\big(2e^{2m/s_j}+2-4e^{m/s_j}\big)
 =\frac{n s_j}{2}\,e^{-2m}\big(e^{m/s_j}-1\big)^2,
\]
proving \eqref{eq:var_pois}. Since $s_j(e^{m/s_j}-1)^2=s_j(e^{2m/s_j}-1)-2s_j(e^{m/s_j}-1)$, summing over $j=1,\ldots,h$ telescopes to $n e^{-2m}[(e^m-1)-n(e^{m/n}-1)]=n e^{-m}(1-e^{-m})-\operatorname{Var}_{\mathrm{Pois}}(H_h)$. For $j=1$, \eqref{eq:var_pois} gives $\lambda(1-\sqrt{\lambda/n})^2$; for $j\ge2$, $e^{m/s_j}-1\le e^{m/s_j}$ and monotonicity in $s_j\ge4$ yield $\operatorname{Var}_{\mathrm{Pois}}(Z_j)\le 2\lambda^{3/2}2^{-h/2}$ (and similarly $\operatorname{Var}_{\mathrm{fixed}}(Z_j)\le 2^{-h/2+O(1)}$ via $1-u\le e^{-u}$).

For part~2, $E_2(\theta)=H_2(\theta)-\frac32+\frac\theta 2$ is strictly concave on $(0,1)$ with derivative $E_2'(\theta)=\log_2\frac{1-\theta}{\theta}+\frac12$, which vanishes uniquely at $(1-\theta_*)/\theta_*=2^{-1/2}$, i.e., $\theta_*=\frac{1}{1+2^{-1/2}}=2-\sqrt{2}$, giving $E_2(\theta_*)=H_2(2-\sqrt{2})-\frac{1+\sqrt{2}}{2}\approx -0.228447<0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:barriers}]
For part~1, $N_{y_*}=0$ deterministically ($U\ge1$, $\Prb(U=0)=0$), whereas for $y\ne y_*$, $N_y\sim\mathrm{Bin}(T,(n-1)^{-1})$ with mean $T/(n-1)=m+m/(n-1)$. Direct expansion gives:
\begin{align*}
 \E\Big[\frac1n\sum_{y\in\F_2^h}(N_y-m)^2\Big]
 &= \frac{m^2}{n}+\frac{n-1}{n}\Big(\frac{T}{n-1}\Big(1-\frac{1}{n-1}\Big)+\frac{m^2}{(n-1)^2}\Big)\\
 &= m\Big(1-\frac1n\Big)+\frac{m^2}{n-1}-\frac{m}{n(n-1)},\\
 \E[A_S] &= T\,\E[\chi_S(W_1)]=-\frac{T}{n-1}\chi_S(y_*)\qquad(S\ne0),
\end{align*}
and for any $u\ne0$, separating the two pairs involving $y_*$ from the $n-2$ remaining pairs yields
\[
 \E\Big[\frac1n\sum_{y\in\F_2^h}(N_y-m)(N_{y\oplus u}-m)\Big]
 =-\frac{m}{n}-\frac{m^2}{(n-1)^2}+\frac{m}{n(n-1)^2}.
\]
For the $k$-th factorial moment, $\E[(N_{y_*})_k]=0$ while $\E[(N_y)_k]=(T)_k/(n-1)^k$ for $y\ne y_*$, so averaging over all $n$ words yields $\frac{n-1}{n}\frac{(T)_k}{(n-1)^k}=\frac{(T)_k}{n^k}(1-n^{-1})^{-(k-1)}$.

For part~2, changing a single row of $\Pp$ changes the sum $\sum_{p\in\Pp}f_S(p)$ by at most~$2$, so $|\mu_S(\widetilde\Pp)-\mu_S(\Pp)|\le 2/P$ for every nonempty $S\subseteq\{1,\ldots,T\}$. (When $T>P$, the $T$ vectors $(f_i(p))_{p\in\Pp}\in\{\pm1\}^P$ are multiplicatively dependent over $\F_2$, so some nonempty $S$ has $f_S\equiv 1$ and $\mu_S=1$.) Coupling panels sampled from $\Pp$ and $\widetilde\Pp$ identically whenever the modified row is not drawn gives $\TV(\Law(\widetilde U),\Law(U))\le h/P$. On the event (of probability $h/P$) that the modified all-$+1$ row is drawn as row~$r$, every column has $(W_i)_r=0$, so all $2^{h-1}$ words with $y_r=1$ are unvisited, giving $\widetilde U\ge 2^{h-1}$ and $\E[\widetilde U]\ge (h/P)2^{h-1}$.
\end{proof}


\begin{thebibliography}{9}
\bibitem{IK} H. Iwaniec and E. Kowalski. \emph{Analytic Number Theory}. AMS Colloquium Publications 53, 2004. See Theorems~5.13, 5.28, and~10.4.
\bibitem{Mont} H. L. Montgomery. \emph{Topics in Multiplicative Number Theory}. Lecture Notes in Mathematics 227, Springer, 1971. See Theorem~12.1.
\end{thebibliography}
\end{document}